\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\usepackage[hmargin=26mm,vmargin=21mm]{geometry}
\usepackage[hidelinks]{hyperref}
\title{The \(L\)-Space Trichotomy for All Torus Gluings of Two \((-2,3,2s+1)\)-Pretzel Exteriors}
\author{requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For \(s\ge3\), the weak and regular order-detected slopes of the
\((-2,3,2s+1)\)-pretzel exterior are exactly the closed projective arc from
the meridian through the negative slopes to \(2s+3\). In particular, for
every orientation-reversing torus gluing of two such exteriors, the
intersection of the corresponding arcs characterizes left-orderability,
being a non-\(L\)-space, and admitting a co-orientable taut foliation.
The order obstruction uses the exterior group itself, not a filling
quotient.
\end{abstract}
\section*{Statement and scope}
Let \(M_s\) be the exterior of \(P(-2,3,2s+1)\), \(s\ge3\), with
meridian \(M\) and preferred longitude \(L\). A finite slope \(r=p/q\)
denotes the line of \(M^pL^q\); write
\(I_s=(-\infty,2s+3]\cup\{\infty\}\) in the real projective slope
circle. Both weak and regular order detection give exactly \(I_s\).
For any orientation-reversing homeomorphism
\(\phi:\partial M_t\to\partial M_s\), the manifold
\(W=M_s\cup_\phi M_t\) is a non-\(L\)-space, has left-orderable
fundamental group, and carries a co-orientable taut foliation precisely
when \(I_s\cap\phi(I_t)\ne\varnothing\); each of the three properties is
equivalent to this condition. This does not assert left-orderability
of the fillings at either endpoint of the arc.

\section*{The exterior order obstruction}
Use Nie's Theorem 5 \cite{nie} (the presentation is due to Nakae).
With \(c=M\), the exterior group is generated by \(c,l\), with relator
\[
 R=clcl^{-1}c^{-1}l^{-s}c^{-1}l^{-1}clcl^{s-1},
 \qquad L=c^{-(2s-2)}lcl^scl^sclc^{-(2s+9)}.
\]
Choose a left-order and its dynamical realization on the line, with
evaluation at a basepoint \(x_0\) recovering signs and with no common
fixed point for the whole group. The peripheral subgroup has no common
fixed point: if \(c\) fixes \(x\) and \(l(x)>x\), the positive \(l\)
powers and the intervening powers of \(c\) in the longitude word give
\(L(x)>x\). If \(l(x)<x\), they give \(L(x)<x\). If \(l(x)=x\), both
generators fix \(x\), a contradiction. The peripheral orbit of \(x_0\)
therefore has no finite supremum or infimum, since any such endpoint
would be preserved by the peripheral subgroup.

If a weakly detected finite slope \(r>2s+3=b\) occurred, replace the
order by its opposite if needed. The sign on a peripheral element
\(c^uL^v\) off its detected line is then the sign of \(u-rv\). Any
peripheral element on which this linear form is positive has positive
powers cofinal above and negative powers cofinal below in the
peripheral order, by comparison of the linear values. Its orbit of
\(x_0\) is thus unbounded in both directions. An increasing
homeomorphism with such an orbit has no fixed point and moves every
point to the right. Applying this to \(c\) and \((c^bL)^{-1}\) yields
\(c>\mathrm{id}\) and \(K=c^bL<\mathrm{id}\) pointwise.

We now adapt the strict word inequalities of \cite{nie}. Put
\(S=lcl^scl\). The identity \((clc)S^{-1}cS=R(lcl)=lcl\) gives
\(clc<lcl\). Inductively one obtains
\(c^s l c<l c l^s\) and \(c l c^s<l^s c l\): multiply the first
inequality on the left by \(c\), use \(clc<lcl\), and then use the
induction hypothesis; apply the same argument on the other side for
the second inequality. Because \(c\) and \(L\) commute,
\[
 Kc=c^{s-2}Lc^{s+6}
     =c^{-s}(lcl^{s})c(l^{s}cl)c^{-s-3}.
\]
Composition on either side preserves pointwise inequalities. Both
inductive inequalities give the first strict inequality below, and
\(clc<lcl\) gives the second:
\[
 c>Kc>lc^3lc^{-3}
 =lc^2l^{-1}(lcl)c^{-3}
 >lc^2l^{-1}(clc)c^{-3}
 =l(lc^{-2})^{-1}c(lc^{-2})>l.
\]
But \(c>l\) and \(clc<lcl\) give
\[
 cl=(clc)c^{-1}<(lcl)c^{-1}<lc
 =c^{-1}(clc)<c^{-1}(lcl)<cl,
\]
a contradiction. This rules out the entire real open interval
\(r>b\), without assuming a relation on a Dehn filling.

\section*{Detection intervals and gluing}
Zhao's Proposition 1.8 \cite{zhao} proves left-orderability of the
fillings at every rational \(r<b\). These slopes are strongly
order-detected by Boyer--Clay's Corollary 1.10 \cite{bc}, hence regularly
order-detected by their Corollary 8.5. Regular detection is closed by
their Proposition 7.6, so it contains the projective closure \(I_s\).
The obstruction above and the inclusion of regular in weak detection
give equality for both. Boyer--Clay's Theorem 1.7 then gives boundary
cofinality of every left-order, and their Theorem 1.6 gives the claimed
left-orderability criterion. The hyperbolic knot exteriors are
irreducible with incompressible boundary, as required there.

Boyer--Gordon--Hu's pretzel example in Section 10.4 \cite{bgh} gives the
same closed arc for non-\(L\)-space and foliation detection.
Their Theorem 11.9 gives the corresponding gluing equivalences for
rational matched slopes. Since the gluing acts by an integral
projective transformation, the two closed arcs have rational endpoints.
A nonempty intersection either contains an open arc or includes an
endpoint, so always contains a rational slope. This proves the last
two equivalences. The genus formula and known filling results are
inputs; the added step is the full open-interval obstruction for
orders of the exterior itself. In the terminology of Clay--Watson,
Theorem 11 of \cite{cw} previously supplied the larger decay threshold
\(2s+11\); the threshold relevant to the detection calculation here is
\(2s+3\).

\noindent AI tools used: ChatGPT

\begin{thebibliography}{9}
\bibitem{nie} Z. Nie, \emph{Left-orderability for surgeries on
\((-2,3,2s+1)\)-pretzel knots},
\href{https://arxiv.org/abs/1803.00076v1}{arXiv:1803.00076v1}.
\bibitem{cw} A. Clay and L. Watson, \emph{On cabled knots, Dehn surgery,
and left-orderable fundamental groups},
\href{https://arxiv.org/abs/1103.2358}{arXiv:1103.2358}, Theorem 11.
\bibitem{zhao} B. Zhao, \emph{Left-orderability in Dehn fillings of
pseudo-Anosov mapping tori}, \href{https://arxiv.org/abs/2604.04629v2}{arXiv:2604.04629v2}.
\bibitem{bc} S. Boyer and A. Clay, \emph{Order-detection of slopes on
the boundaries of knot manifolds}, Groups Geom. Dyn. 18 (2024),
1317--1348, \href{https://doi.org/10.4171/GGD/784}{doi:10.4171/GGD/784}.
\bibitem{bgh} S. Boyer, C. McA. Gordon, and Y. Hu, \emph{Slope
detection, taut foliations, and the relative \(L\)-space conjecture},
\href{https://arxiv.org/abs/2508.06395v1}{arXiv:2508.06395v1}.
\end{thebibliography}
\end{document}